\documentclass[12pt,letterpaper,reqno]{amsart}
\usepackage[letterpaper,margin=1in,headheight=13pt,headsep=11pt,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[bookmarksnumbered,hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A cube-root bound for Chowla's cosine problem},pdfauthor={Xiyu Hu},pdfsubject={Chowla's cosine problem and Ruzsa's coefficient question.}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\var}{\operatorname{Var}}
\newcommand{\HH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\cI}{\mathcal I}
\newcommand{\dtint}{\int_0^\infty\!\!\int_{\T}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\proofstep}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\runhead}[1]{\par\medskip\noindent\phantomsection\textbf{#1.}\enspace\addcontentsline{toc}{subsection}{#1}}
\hypersetup{bookmarksdepth=2}
\makeatletter
\def\l@subsection{\@tocline{2}{0pt}{3pc}{3pc}{}}
\makeatother
\allowdisplaybreaks[1]
\title{A cube-root bound for Chowla's cosine problem}
\author{Xiyu Hu}
\begin{document}
\begin{abstract}
We improve the exponent in Chowla's cosine problem from $1/4$ to $1/3$.
For every set $A$ of $N$ distinct positive integers, we prove that
\[
             \min_{x\in\R/\Z}\sum_{a\in A}\cos(2\pi ax)
                       \le -cN^{1/3},
\]
where $c>0$ is absolute. The bound follows from a critical $L^{3/2}$
estimate for the negative part of a weighted cosine sum. We also
deduce a cube-root bound for Ruzsa's problem with coefficients in
$[0.99,1.01]$ and sharp one-sided $L^p$ bounds for $1<p\le3/2$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

A sum of $N$ cosines with distinct positive integer frequencies has
maximum $N$ and mean zero. Chowla \cite{Cho} asked how far below
zero such a sum must fall.

\begin{thm}[Chowla's cosine problem]\label{thm:main}
There is an absolute constant $c>0$ such that, for every set $A$ of
$N\ge1$ distinct positive integers,
\begin{equation}\label{eq:chowla}
     -\min_{x\in\R/\Z}\sum_{a\in A}\cos(2\pi ax)\ge cN^{1/3}.
\end{equation}
\end{thm}

The improvement from $1/4$ to $1/3$ is uniform in the largest
frequency. Bourgain \cite{Bou} and Ruzsa \cite{Ruz} obtained
superlogarithmic bounds. Bedert \cite{Bed} and independently Jin,
Milojevi\'c, Tomon and Zhang \cite{JMTZ} obtained polynomial bounds.
Bedert's revised paper gives $N^{1/5-o(1)}$. Shankar \cite{Sha}
proved a bound of order $(N/\log(2N))^{1/4}$ using a probability
measure on triples of phases. Correia \cite{Cor} gave a log-free
$N^{1/4}$ bound. We retain Shankar's three phases and test them
against an odd function obtained by differentiating the heat flow.

\begin{rem}\label{rem:zeng}
We obtained our main result independently of Zeng, whose preprint
appeared while we were revising this paper. Zeng
\cite[Theorem~1.9]{Zen} announced the same $N^{1/3}$ bound as in
Theorem~\ref{thm:main}. Both arguments use the symmetry of triples
with $x+y+z=0$. Our approach comes from Fourier analysis. We
differentiate the heat flow in space and integrate in time to give
each frequency equal weight. Zeng starts from spectral graph theory
and constructs odd test functions using the Hilbert transform
\cite[Section~6]{Zen}. The author obtained the bound on
December~25,~2026, in a conversation with OpenAI's GPT-6.3 Astra.
Since the conversation also covers other results, the author can
share the link privately on request.
\end{rem}

The minimum records the depth of a trough and ignores its width.
To measure both, we study the negative part of the sum. Write
$\T=\R/\Z$ with Haar probability measure $dx$, and put
$h_-=\max(-h,0)$ and $h_+=\max(h,0)$. For $A$ as in the theorem, let
\[
 C_{A,d}(x)=\sum_{a\in A}d_a\cos(2\pi ax),\qquad C_A=C_{A,1},
 \qquad K(A)=-\min_{\T} C_A .
\]
We use $\ll$ and $\gg$ for inequalities up to positive constants and
indicate dependence by subscripts. The estimate behind
Theorem~\ref{thm:main} allows the weights to vary independently.

\begin{prop}[Critical estimate]\label{prop:critical}
For any real coefficients $0.99\le d_a\le1.01$, put $g=(C_{A,d})_-$.
Then, uniformly in $A$ and the coefficients,
\begin{equation}\label{eq:main}
                   \int_{\T}g^{3/2}\,dx\gg\sqrt N .
\end{equation}
\end{prop}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
Set $d_a=1$ for all $a$. Since $\T$ has measure one,
\[
 K(A)=\norm{(C_A)_-}_\infty
   \ge\left(\int_{\T}(C_A)_-^{3/2}\,dx\right)^{2/3}
   \gg (\sqrt N)^{2/3}=N^{1/3}.\qedhere
\]
\end{proof}

There is an important distinction between choosing coefficients in a
fixed finite set and allowing each coefficient to range over an interval.
Bedert \cite[Theorem 1.2 and p.~2]{Bed} proves a polynomial bound in
the former setting and records Ruzsa's question for the interval
$[0.99,1.01]$. The number of different coefficients can then be as
large as $N$. This distinction matters even for a very short interval,
since an error of $0.01$ in each term can add up to $0.01N$.

\begin{cor}[Ruzsa's variable-coefficient problem]\label{cor:ruzsa}
For every choice of real $d_a\in[0.99,1.01]$ one has
\[
       \min_{x\in\T}\sum_{a\in A}d_a\cos(2\pi ax)\le-cN^{1/3}
\]
with an absolute $c>0$, independent of the number of distinct weights.
\end{cor}
\begin{proof}
Apply the same norm comparison to \eqref{eq:main} with the given
weights. In fact $\norm{(C_{A,d})_-}_p\gg N^{1/3}$ for every
$3/2\le p\le\infty$.
\end{proof}

\begin{cor}[Sharp integral bounds]\label{cor:sharp}
For every fixed $1<p\le3/2$ one has
\[
 \inf_{|A|=N}\norm{(C_A)_-}_p
 \asymp_p
 \inf_{\substack{|A|=N\\0.99\le d_a\le1.01}}\norm{(C_{A,d})_-}_p
 \asymp_p N^{1-1/p}.
\]
\end{cor}
\begin{proof}
For the lower bound apply \eqref{eq:main} and use $g\le1.01N$ in
$g^{3/2}\le(1.01N)^{3/2-p}g^p$.
For the other direction take $A=\{1,\ldots,N\}$ and $d_a=1$. The
geometric sum formula gives
\[
 1+2C_A(x)=\frac{\sin((2N+1)\pi x)}{\sin(\pi x)},\qquad
 |C_A(x)|\ll\min\{N,\operatorname{dist}(x,\Z)^{-1}\}.
\]
Splitting the integral at distance $1/N$ proves the assertion.
\end{proof}

The example also explains why a sharp integral estimate can leave the
extremal problem for the minimum unresolved. At
$x=3/(2(2N+1))$ the numerator in the displayed quotient equals $-1$.
The negative part has height comparable to $N$ there, even though its
$L^{3/2}$ norm is only of order $N^{1/3}$. The two ways of measuring
the negative part can therefore differ by a factor of order $N^{2/3}$.

A useful consequence of \eqref{eq:main} is
\begin{equation}\label{eq:spread}
          N\ll\norm{g}_1\norm{g}_2^2
            \le \norm{g}_\infty\norm{g}_1^2 .
\end{equation}
The first inequality follows by applying Cauchy--Schwarz to
$g^{1/2}g$. In particular, small negative mass forces a deeper minimum.
If $\norm{g}_\infty\le C N^{1/3}$, then $\norm{g}_1\gg_C N^{1/3}$.
It follows by splitting the integral at a sufficiently small multiple
of $N^{1/3}$ that $g\gg_C N^{1/3}$ on a set of measure $\gg_C1$.

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection*{Proof overview and key insights}
\leavevmode\par\nobreak\smallskip\noindent
Theorem~\ref{thm:main} asks for one point where the sum is
sufficiently negative. We can prove its existence without locating it.
How little can we add to the sum to make it nonnegative
\emph{everywhere}? The shifted sum lets us put a probability measure
on three steps of a closed path. A restriction on the correlations
of those steps will force the shift to be large.

A recurring idea in the author's work is to organize local
comparisons so that they constrain one another. In the approach
to Sarnak's conjecture over number fields \cite[Section~4]{HuS},
comparing two paths with common endpoints eliminates the data at
one end and constrains the polynomial at the other. In work on
Vinogradov's mean value problem \cite{HuV}, a congruence limits
how often distinct torsion cosets can project to the same point.
A further unpublished argument on the critical moment asks when
lifts in different prime directions are compatible.
In the Bourgain--Konyagin sine-sum problem \cite[Part~I]{Hu},
we limit the weight of an edge before testing its direction.
This prevents a large mass at the far endpoint from amplifying
an error in that test.

A similar choice arises in joint work with Yifan Jing on the
Lonely Runner Conjecture \cite{HJ}. Restricting a GCD graph to
valuation classes can raise its density while leaving very few
speeds. Jing refined the argument of Green and Walker \cite{GW},
which builds on work of Koukoulopoulos and Maynard \cite{KM}.
The quantity maximized in \cite[Proposition~7.1]{HJ} penalizes
the loss of vertices, so the choice of classes takes account of
how many speeds survive.

The freedom to discard some local information is important.
One can weaken a test where errors would otherwise be amplified,
provided enough of the original comparisons survive. In the
present problem we can also argue in reverse.
\emph{The requirement that three pairwise correlations be realized
simultaneously gives a lower bound on the energy lost by this
particular weakening.} The heat equation gives an upper bound on
the very same loss.

\proofstep{From one point to three increments}
Write $F=2C_A$, $n=2N$, $K=-\min F$, and $q=K+F$. Since the
Fourier coefficients of $F$ are zeros and ones, $F*F=F$. Hence
\begin{equation}\label{eq:ovshift}
 q\ge0,\qquad \int_\T q=K,\qquad q*q=q+h,\qquad h=K^2-K .
\end{equation}
Here $K\ge1$ since a Fourier coefficient of $q$ equals one.
Adding the constant has given us positivity at the cost of a
constant error in the convolution identity. The shift $K$ now
controls two quantities, the mass and the convolution error.

Let $u_t=e^{t\partial_x^2}q$ and fix $t>0$. Following Shankar
\cite{Sha}, take three increments $x+y+z=0$ with joint law
proportional to $u_t(x)u_t(y)u_t(z)\,dx\,dy$.
For a bounded odd function $v$ put $V_1=v(x)$, $V_2=v(y)$, $V_3=v(z)$.
The variables are centered by reflection and exchangeable by
permutation. Thus
\[
 0\le\E(V_1+V_2+V_3)^2
    =3\E V_1^2+6\E V_1V_2 .
\]
Their common pairwise correlation is at least $-1/2$ whenever
the variance is positive. Two increments would give only
$v(x)+v(-x)=0$.

To express this restriction in terms of $F$, put $\psi=u_tv$.
Reflecting $y$ in the cross term produces a minus sign. Integrating
out one increment in the diagonal term gives $u_t*u_t=u_{2t}+h$.
After cancelling the normalizing factor the inequality reads
\begin{equation}\label{eq:ovsquare}
 2\ip{\psi}{u_t*\psi}
 \le\int_\T u_{2t}\frac{\psi^2}{u_t}
     +\int_\T h\frac{\psi^2}{u_t}.
\end{equation}

\proofstep{Why each frequency should count once}
Which odd test makes the convolution on the left explicit?
Differentiating $u_t$ removes the added constant and turns the
cosines into sines. Better still, the convolution identity survives
differentiation,
\[
       u_t*u_t'=(u_t*u_t)'=u_{2t}' .
\]
There is a price. Differentiation favors high frequencies.
Under the heat flow these same frequencies decay faster.
Integrating in time compensates exactly for the weight from
differentiation. The squared derivative at
frequency $a\ne0$ contributes $\lambda_a=4\pi^2a^2$, while that
frequency survives for a time of order $\lambda_a^{-1}$. Indeed,
\begin{equation}\label{eq:lifetime}
 \int_0^\infty\lambda_a e^{-\alpha\lambda_a t}\,dt
       =\frac1\alpha\qquad(\alpha>0).
\end{equation}
With $\psi=u_t'$ the cross term contains three heat multipliers.
The diagonal at equal times would contain two. Per frequency the
difference is
\begin{equation}\label{eq:gap}
 2\omega:=
 \underbrace{2\int_0^\infty e^{-3s}\,ds}_{\text{cross terms}}
 -
 \underbrace{\int_0^\infty e^{-2s}\,ds}_{\text{diagonal at equal times}}
 =\frac23-\frac12 .
\end{equation}
If we replaced $u_{2t}$ by $u_t$ and omitted $h$, integrating
\eqref{eq:ovsquare} would give $2n/3\le n/2$. In probabilistic
terms, the ratio of the integrated, unnormalized pair moment to
this model second moment would be
\[
                  \frac{-n/3}{n/2}=-\frac23<-\frac12 .
\]
Thus the model predicts more negative correlation than three
increments can have. The two omitted terms must account for the
discrepancy.

Can the change from $t$ to $2t$ alone do this?
Lemma~\ref{lem:heat} shows that it accounts for at most half.
When we vary the ratio of the times, the heat equation forces
the second Taylor coefficient down if the first is large.
Figure~\ref{fig:gap} shows this constraint. A gap of at least
$\omega n$ remains for the term involving $h$ to explain.

\proofstep{Where the sine-sum argument enters}
In the author's work on the Bourgain--Konyagin sine-sum problem
\cite[Part~I, Section~I.2]{Hu}, a directed edge $(x,y)$ initially
has weight $\sqrt{P(x)P(y)}$, where $P$ is a random subset-sum law.
Before testing its direction we cap this weight at $\sqrt p\,P(x)$,
where $p$ is the inclusion probability. Even if the direction is
misread, a large value of $P(y)$ can no longer magnify the error.
The remaining question is how much forward mass survives the cap.

Here the dangerous factor in \eqref{eq:ovsquare} is $h/u_t$.
It is large where the density is small compared with $h$. At each
point we can decide how much of the derivative to keep. Keeping
$s$ in place of $u_t'$ costs $(u_t'-s)^2$ in lost energy and
$(h/u_t)s^2$ in the last term of \eqref{eq:ovsquare}. Minimizing
their sum gives the test
\begin{equation}\label{eq:ovmin}
 \psi_t=\underset{s\in\R}{\operatorname{argmin}}\,
 \left\{(u_t'-s)^2+\frac h{u_t}s^2\right\}
       =\frac{u_t}{u_t+h}\,u_t'.
\end{equation}
Thus we keep nearly the full derivative where $u_t\gg h$ and
suppress it where $u_t\ll h$. As in the sine-sum problem, the
decision about how much to keep is made locally, before summing
the errors. The new feature is that we can estimate the resulting
loss from both sides.

\proofstep{Why a cube root appears}
Set $R_0=\int_0^\infty\norm{u_t'-\psi_t}_2^2\,dt$.
How much energy \emph{must} the cutoff discard? The left side of
\eqref{eq:ovsquare}, integrated in time, is at least
$2n/3-O(\sqrt{nR_0})$ by positivity of the Fourier multiplier
(Section~\ref{sec:direct}). On the right, $|\psi_t|\le |u_t'|$
and $h\psi_t^2/u_t\le |u_t'||u_t'-\psi_t|$. The latter term
contributes $O(\sqrt{nR_0})$ by Cauchy--Schwarz. Since the change of time leaves a gap of at least $\omega n$,
we conclude that
\[
                    \omega n\ll\sqrt{nR_0},\qquad n\ll R_0 .
\]
How much energy \emph{can} the cutoff discard? Its discarded
fraction at density $s$ is $h/(s+h)$. For $h>0$ the square of this
fraction determines the convex function we need,
\[
 \Phi_h(0)=\Phi_h'(0)=0,\qquad
 \Phi_h''(s)=\left(\frac h{s+h}\right)^2,\qquad
 \int_0^\infty\Phi_h''(s)\,ds=h .
\]
Thus $\Phi_h(s)\le hs$. The heat equation gives the exact identity
\[
 -\frac{d}{dt}\int_\T\Phi_h(u_t)
 =\int_\T\Phi_h''(u_t)|u_t'|^2=\norm{u_t'-\psi_t}_2^2 .
\]
As $u_t\to K$ when $t\to\infty$, this yields
$R_0=\int_\T\Phi_h(q)-\Phi_h(K)\le h\int_\T q$.
For $h=0$ the loss vanishes. Putting the two bounds together gives
\begin{equation}\label{eq:cubic}
 \boxed{\displaystyle\quad
 n\ \ll\ R_0\ \le\
 \underbrace{(K^2-K)}_{\text{convolution error}}\,
 \underbrace{K}_{\text{mass of }q}\ \le\ K^3 \quad}
\end{equation}
Two powers of $K$ come from convolving the added constant with
itself. The third comes from the mass of the shifted sum. Since $K=2K(A)$ and $n=2N$, this gives the cube root.

\proofstep{From the minimum to the critical estimate}
We have added $K$ even at points where $F$ was already positive.
What if we add only what each point needs? The smallest correction
is $g=F_-$, and the quadratic error $K^2$ is replaced by a term
involving $g*g$. After averaging the cost of the moving cutoff we
pair this convolution with a maximal function of a third copy of $g$. Young's inequality selects precisely
$L^{3/2}*L^{3/2}\subset L^3$. This is the origin of
Proposition~\ref{prop:critical}. For varying coefficients we must
also control the failure of $F*F=F$. The same gap allows a small
relative error in this identity.

\runhead{Organization}
Section~\ref{sec:motivation} passes from a constant shift to a
pointwise correction. For the direct proof of Theorem~\ref{thm:main}
one may read Lemmas~\ref{lem:three} and~\ref{lem:heat} and then
Section~\ref{sec:direct}. The proof of Proposition~\ref{prop:critical}
also uses the moving cutoff in Section~\ref{sec:cut} and the mixed
estimate proved in Appendix~\ref{app:mixed}. Sections~\ref{sec:unit}
and~\ref{sec:weights} assemble these estimates.
Section~\ref{sec:beyond} discusses a conditional approach to
improving the exponent.

\begin{center}
  \textbf{Lean 4 formalization of the cube-root bound}\\[2pt]
  \href{https://github.com/hxypqr/chowla-cosine-one-third-bound-lean4}{%
    \textcolor[HTML]{7030A0}{\textnormal{https://github.com/hxypqr/chowla-cosine-one-third-bound-lean4}}}
\end{center}

\runhead{AI statement}
This work grew out of a discussion between the author and OpenAI's
GPT-6.3 Astra. The author posed the problem and suggested the connection
with his work on sine sums. GPT-6.3 Astra developed most of the argument,
checked the estimates and drafted most of the text. The author has
checked and understood parts of the proof.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{From a constant shift to a moving cutoff}\label{sec:motivation}

For unit coefficients let $S=A\cup(-A)$ and put
\[
 n=|S|=2N,\qquad e_a(x)=e^{2\pi iax},\qquad
 F=\sum_{a\in S}e_a=2C_A,\qquad f=F_+,\quad g=F_-.
\]
From here on $g$ denotes the negative part of the symmetric sum.
On $\T$ we use
\[
 (u*v)(x)=\int_\T u(y)v(x-y)\,dy,\qquad
 \widehat u(a)=\int_\T u(x)e_{-a}(x)\,dx .
\]
Write $H_t=\exp(t\partial_x^2)$ and $u_t=H_tu$. A prime on a
function of space denotes the spatial derivative. Let $\Pi_S$
be orthogonal Fourier projection onto $S$. We will use
\begin{equation}\label{eq:idem}
 F*F=F,\qquad F*v=\Pi_Sv,\qquad
 \int f=\int g,\qquad \norm{f}_2^2+\norm{g}_2^2=n .
\end{equation}

\subsection{The cost of enforcing positivity}
For $q=F+K$ the convolution error $q*q-q$ is constant. For
$f=F+g$ the corresponding identity is
\[
 f*f-f=2\Pi_Sg+g*g-g .
\]
The projection costs at most $\norm g_2$ in $L^2$. The convolution
$g*g$ can be large precisely where $H_tf$ is small, so dividing by
$H_tf$ in the diagonal term is dangerous. In the cross term, the
constant $K$ annihilates odd tests under convolution, while $g$
need not. Lemma~\ref{lem:three} accounts for both effects and
leaves the quadratic error $3g*g$ and the linear term $4\Pi_Sg$.

\subsection{How the cutoff pays for itself}
At density $b=H_tf>0$ and threshold $d\ge0$, the pointwise
minimization in \eqref{eq:ovmin} gives
\begin{equation}\label{eq:cut}
 v=\frac{b'}{b+d},\qquad \psi=bv,\qquad
 b'-\psi=\frac{d}{b+d}b'.
\end{equation}
At the minimum the two terms obey the exact identity
\[
 \underbrace{|b'-\psi|^2}_{\text{energy discarded}}
   +\underbrace{\frac db\psi^2}_{\text{error retained}}
       =b'(b'-\psi).
\]
Consequently a bound on the discarded energy controls the other
term by Cauchy--Schwarz. This also explains why the square of the
discarded fraction is the useful quantity. For fixed $D>0$ the
fraction $D/(s+D)$ has a logarithmically divergent integral over
$s\ge0$, whereas its square has integral $D$. Integrating the
square twice gives
\[
 \Phi_D(s)=Ds-D^2\log(1+s/D),\qquad
 0\le\Phi_D(s)\le Ds .
\]
For $D=0$ set $\Phi_0=0$. Along a heat flow $b_t=H_tf$,
integration by parts yields
\begin{equation}\label{eq:primitive}
 -\frac{d}{dt}\int_\T\Phi_D(b_t)
 =\int_\T\left(\frac{D}{b_t+D}\right)^2|b_t'|^2 .
\end{equation}

Take $d_t=3H_{2t}(g*g)$ in \eqref{eq:cut}. Freezing $d_t$ at its
supremum loses spatial information. Letting $D=d_t$ in
\eqref{eq:primitive} introduces derivatives of unknown sign.
Section~\ref{sec:cut} follows a heat path backwards and replaces the
threshold by its running maximum, whose increments have a fixed sign.

\section{The square on three phases}\label{sec:three}

We give the algebra in a form that will also apply to the weighted
problem. In this section $F$ is any nonzero, real, even trigonometric
polynomial of mean zero. Put
\[
 f=F_+,\quad g=F_-,\quad b_t=H_tf,\quad G_t=H_tg,\quad E=F*F-F.
\]
We have $b_t>0$ for $t>0$. All pairings on the circle use real
functions, and $\ip{u}{v}=\int_\T uv$.

\begin{lem}\label{lem:three}
For $t>0$ and any real odd $\psi\in L^2(\T)$,
\begin{equation}\label{eq:square}
 2\ip{\psi}{F_t*\psi}\le
 \int_\T \left(b_{2t}+3H_{2t}(g*g)+H_{2t}|E+4F*g|\right)
                         \frac{\psi^2}{b_t}.
\end{equation}
\end{lem}
\begin{proof}
Fix $t$, abbreviate $b=b_t$, $G=G_t$, and set $v=\psi/b$. With
$z=-x-y$, the integral
\[
 \int_{\T^2} b(x)b(y)b(z)
       \big(v(x)+v(y)+v(z)\big)^2\,dx\,dy
\]
is nonnegative. Permuting the three variables preserves the measure.
A diagonal term is $\int(b*b)\psi^2/b$. In a cross term we have
\[
 \int_{\T^2}\psi(x)\psi(y)b(x+y)\,dx\,dy
       =-\ip{\psi}{b*\psi},
\]
by changing $y$ to $-y$. Dividing by three gives
$2\ip{\psi}{b*\psi}\le\int(b*b)\psi^2/b$.

We must replace $b$ in the convolution on the left by $F_t=b-G$.
Although $G$ is pointwise nonnegative, its convolution operator need
not be positive semidefinite. Instead, integrate
\[
 2|\psi(x)\psi(y)|\le
 \frac{\psi(x)^2}{b(x)}b(y)+\frac{\psi(y)^2}{b(y)}b(x)
\]
against $G(x-y)$. It follows that
$|\ip{\psi}{G*\psi}|\le\int(G*b)\psi^2/b$.
Finally, convolution adds the two heat times, and
\begin{align*}
 b*b+2G*b
   &=H_{2t}\big(F*F+4F*g+3g*g\big)\\
   &=b_{2t}+H_{2t}\big(E+4F*g+3g*g-g\big).
\end{align*}
Discarding $-H_{2t}g$ gives \eqref{eq:square}.
\end{proof}

The identity in the last line specifies which error to put in the
denominator. The term $g*g$ is quadratic in the negative part.
The term $F*g$ is linear in $g$ and is bounded on $L^2$ by a
Fourier multiplier estimate. We separate them by setting
\begin{equation}\label{eq:d}
 d_t=3H_{2t}(g*g),\qquad
 \psi_t=\frac{b_t b_t'}{b_t+d_t},\qquad
 R=\dtint \left(\frac{d_t}{b_t+d_t}\right)^2|b_t'|^2\,dx\,dt .
\end{equation}
In particular, $R=\int_0^\infty\norm{\psi_t-b_t'}_2^2\,dt$.
For nonnegative $u,v$ write
\begin{equation}\label{eq:I}
 \cI(u,v)=\dtint (H_{2t}v)\frac{|(H_tu)'|^2}{H_tu}\,dx\,dt,
 \qquad J(u)=\cI(u,u),
\end{equation}
with value zero when $u=0$.

\begin{lem}\label{lem:upper}
For the test in \eqref{eq:d} we have
\begin{equation}\label{eq:upper}
 2\int_0^\infty\ip{\psi_t}{F_t*\psi_t}\,dt
 \le J(f)+\sqrt{\var(f)/2}\sqrt R+\cI(f,|E+4F*g|).
\end{equation}
\end{lem}
\begin{proof}
Use $|\psi_t|\le |b_t'|$ on the first and last terms in
\eqref{eq:square}. On the remaining term the cutoff gives
\[
 d_t\frac{\psi_t^2}{b_t}
     =\frac{d_tb_t}{(b_t+d_t)^2}|b_t'|^2
     \le |b_t'||b_t'-\psi_t|.
\]
Apply Cauchy--Schwarz and the energy identity
\begin{equation}\label{eq:energy}
 \dtint |(H_tu)'|^2\,dx\,dt=\tfrac12\var(u),\qquad
 \var(u)=\int_\T\left|u-\int_\T u\right|^2 .
\end{equation}
The identity follows immediately from \eqref{eq:lifetime}.
\end{proof}

\section{The two heat times}\label{sec:heat}

If we replaced the weight $H_{2t}u$ in $J(u)$ by $H_tu$,
the factors would cancel and \eqref{eq:energy} would give exactly
$\var(u)/2$. Convolution forces us to double the time. How much of
the gap in \eqref{eq:gap} can this change consume?

\begin{lem}[The diagonal term]\label{lem:heat}
For every nonnegative $u\in L^2(\T)$,
\begin{equation}\label{eq:theta}
 J(u)-\tfrac12\var(u)\le\omega\var(u),\qquad
 \omega=\tfrac12\big(\tfrac23-\tfrac12\big).
\end{equation}
In particular $J(u)\le(\tfrac23-\omega)\var(u)$.
\end{lem}

The proof has two ingredients. Varying the ratio of the heat times
gives an orthogonal expansion of their difference. The heat equation
then relates the first two coefficients of the integral. A large
first coefficient forces the second one down. This is the reason to
keep two terms.

\begin{proof}
By homogeneity we can take $\var(u)=1$ for nonconstant $u$. We first take $u$ smooth
and strictly positive. Set
\[
 U=H_tu,\qquad X=U',\qquad h=(\log U)',\qquad B=tXh.
\]
Use the space $\HH=L^2(\T\times(0,\infty),dx\,dt/t)$, in which
dilations of time preserve the norm. Write the ratio of the two times as $\tau$ and use their
difference divided by their sum as a parameter,
\[
 r=\frac{\tau-1}{\tau+1},\qquad
 \tau_r=\frac{1+r}{1-r},\qquad C_r=H_{\tau_r t}u-U .
\]
Equal times give $r=0$, and doubling gives $r_*=(2-1)/(2+1)=1/3$.
The quantity to be bounded is
\begin{equation}\label{eq:pair}
 J(u)-\tfrac12=\ip{B}{C_{r_*}}_{\HH}.
\end{equation}

\proofstep{The geometry of the time difference}
For $|r|,|s|<1$, Parseval and the change of variable
$y=\lambda_a t$ on each nonzero Fourier mode give
\begin{align}
 \ip{C_r}{C_s}_{\HH}
 &=\int_0^\infty(e^{-\tau_r y}-e^{-y})
                  (e^{-\tau_s y}-e^{-y})\,\frac{dy}{y}\notag\\
 &=\log\frac{(1+\tau_r)(1+\tau_s)}
                 {2(\tau_r+\tau_s)}
   =-\log(1-rs)=\sum_{j\ge1}\frac{(rs)^j}{j}.
 \label{eq:kernel}
\end{align}
The logarithm follows by integrating differences of exponentials.
The dependence on $rs$ explains the choice of $r$. There are no
mixed powers $r^i s^j$ with $i\ne j$, so different Taylor coefficients
are orthogonal. In particular the first two are
\[
 V_1=\left.\partial_r C_r\right|_0=2A,\qquad
 V_2=\left.\tfrac12\partial_r^2 C_r\right|_0
     =2t\partial_t A,\qquad A=tU'' .
\]
Thus $V_1$ is the derivative in logarithmic time, up to the factor
two, and $V_2$ measures its change. Differentiation in $\HH$ is
justified by the same integral as in \eqref{eq:kernel}, with
polynomial factors times decaying exponentials near $r=0$.
Reading off coefficients gives
$\ip{V_i}{V_j}_{\HH}=\mathbf{1}_{i=j}/j$ and
$\ip{C_r}{V_j}_{\HH}=r^j/j$ for $i,j\in\{1,2\}$. Hence
\begin{equation}\label{eq:tail}
 \norm{C_r-rV_1-r^2V_2}_{\HH}^2
   =\sum_{j\ge3}\frac{r^{2j}}j\le\frac{r^6}{3(1-r^2)} .
\end{equation}

\proofstep{The relation between the first two coefficients}
Write $m_j=\ip{B}{V_j}_{\HH}$ and $\beta=\norm{B}_{\HH}^2$.
We claim
\begin{equation}\label{eq:parabola}
 m_1=\tfrac23\beta,\qquad
 \frac{m_2}{\omega}\le
 2-\left(\frac{m_1}{\omega}-1\right)^2 .
\end{equation}
The first identity follows by integrating $(X^3/U)'$ over the
circle. To see why the second coefficient depends on the first,
write $t\partial_t A=A+D$ with $D=t^2 U^{(4)}$. We need to
understand $\ip{B}{D}_{\HH}$. The logarithmic derivative satisfies
\[
 \partial_t h=U^{-2}(U^2h')'.
\]
Consequently, for $I(t)=\int_\T X^2h^2$, integration by parts gives
\[
 \tfrac12 I'(t)=\int_\T X''Xh^2-3\int_\T (Xh')^2 .
\]
Here $X^2h=U^2h^3$, which accounts for the factor three.
Since $(Xh)'=Xh^2+2Xh'$, one more integration by parts gives a square,
\begin{equation}\label{eq:squareheat}
 \int_\T (Xh)U^{(4)}
   =-\tfrac12 I'(t)+\tfrac13\int_\T (X'')^2
                      -3\int_\T (Xh'+X''/3)^2 .
\end{equation}

Let $\ip{\cdot}{\cdot}_0$ and $\norm{\cdot}_0$ refer to $dx\,dt$
and set $Y=t(Xh'+X''/3)$. The identity \eqref{eq:lifetime}
and its first two derivatives in $\alpha$ at $\alpha=2$ give
\[
 \norm X_0^2=\tfrac12,\qquad
 -\ip X{tX''}_0=\norm{tX''}_0^2=\tfrac14=3\omega .
\]
Multiply \eqref{eq:squareheat} by $t^2$ and integrate in time.
The boundary terms vanish by smoothness at zero and exponential
decay at infinity. Since $\int_0^\infty tI(t)\,dt=\beta$, this gives
\[
 \ip{B}{D}_{\HH}=\beta+\omega-3\norm Y_0^2,\qquad
 m_2=4m_1+2\omega-6\norm Y_0^2.
\]
The square contains a component determined by $m_1$.
Indeed, integrating $(U^2h^3)'$ gives
$\iint tX^2h'\,dx\,dt=-2\beta/3=-m_1$. Thus
$\ip X Y_0=-m_1-\omega$.
Writing $Y^\perp$ for the component of $Y$ orthogonal to $X$, we have
\[
 \norm Y_0^2=2(m_1+\omega)^2+\norm{Y^\perp}_0^2 .
\]
In units of $\omega$, put $z=m_1/\omega$ and $w=m_2/\omega$.
Substitution and $12\omega=1$ give the identity
\begin{equation}\label{eq:exact}
 w+(z-1)^2+\frac6\omega\norm{Y^\perp}_0^2=2 .
\end{equation}
This proves \eqref{eq:parabola} and identifies exactly what was
discarded. For $z>1$, each increase in $z$ lowers the upper bound
on $w$.

\proofstep{Doubling the time}
Since $\beta=3\omega z/2$, Cauchy--Schwarz and \eqref{eq:tail} give
for $0\le r<1$
\begin{equation}\label{eq:envelope}
 \frac{\ip{B}{C_r}_{\HH}}{\omega}
 \le rz+r^2w+r^3\sqrt{\frac{z}{2\omega(1-r^2)}} .
\end{equation}
At $r=r_*$, multiplying by $r_*^{-2}$ shows that it suffices to have
\[
 3z+w+\tfrac12\sqrt{3z}\le9 .
\]
Figure~\ref{fig:gap} compares this condition with \eqref{eq:exact}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.1cm,y=.74cm,font=\small]
 \begin{scope}
 \clip (0,-2.9) rectangle (3.23,3.55);
 \fill[black!7] plot[domain=0:3.23,samples=70]
   (\x,{2-(\x-1)^2})--(3.23,-2.9)--(0,-2.9)--cycle;
 \draw[very thick] plot[domain=0:3.23,samples=70]
   (\x,{2-(\x-1)^2});
 \draw[thick,dashed] plot[domain=1.2:3.23,samples=70]
   (\x,{9-3*\x-.5*sqrt(3*\x)});
 \end{scope}
 \draw[->] (0,-2.95)--(0,3.65) node[above] {$w$};
 \draw[->] (-.06,0)--(3.4,0) node[right] {$z$};
 \draw[dotted] (0,2)--(1,2)--(1,0);
 \draw (0,0) node[below left] {$0$}
 (1,0) node[below] {$1$}
 (0,2) node[left] {$2$};
 \fill (1,2) circle (1.2pt);
 \node[anchor=east] at (1.77,-1.02) {$w\le 2-(z-1)^2$};
 \draw[thin,->] (1.8,-.98)--(2.23,.44);
 \node[anchor=west] at (2.04,3.2) {$3z+w+\tfrac12\sqrt{3z}=9$};
 \draw[thin,->] (2.04,3.03)--(1.83,2.42);
\end{tikzpicture}
\caption{The two Taylor coefficients in units of $\omega$.
The heat equation confines $(z,w)$ to the shaded side of the
parabola. The dashed curve is the threshold for doubling the
time, including the bound on the remaining terms.}
\label{fig:gap}
\end{figure}

To check the separation algebraically, use $w\le2-(z-1)^2$ and
$\sqrt{3z}\le(z+3)/2$. The difference between $9$ and the resulting
upper bound is $(z-3)^2+\tfrac34(z-3)+\tfrac12>0$.
This proves \eqref{eq:theta} by \eqref{eq:pair}.
For general nonzero $u\ge0$ apply the result to $H_\epsilon u$
and use Fatou's lemma in \eqref{eq:I}. Constants give zero.
\end{proof}

For the last term of \eqref{eq:upper} we need an estimate linear
in the second input. The two inputs can now be unrelated, so
the relation \eqref{eq:parabola} is unavailable.

\begin{lem}[The mixed term]\label{lem:bell}
There is an absolute $\kappa<2$ such that for all nonnegative
$u,v\in L^2(\T)$,
\begin{equation}\label{eq:bell}
 \cI(u,v)\le\kappa\sqrt{\var(u)}\norm{v}_2.
\end{equation}
\end{lem}

Appendix~\ref{app:mixed} proves this by constructing a function
whose decrease along the two heat flows controls $\cI(u,v)$.
In the weighted problem the ratio $\norm{F*F-F}_2/\norm F_2$
will be denoted by $\delta$. The contribution of $F*F-F$ is then at most
$\kappa\delta$ per unit of energy, leaving a gap of at least
$\omega-\kappa\delta$.

\section{A moving cutoff along the reverse heat flow}\label{sec:cut}

We now estimate the loss $R$ in \eqref{eq:d}. For constant thresholds
the loss is given by \eqref{eq:primitive}. To obtain the
critical integral we need to average the thresholds that are actually
encountered. The following lemma does this for a general nonnegative
cutoff profile $w$.

Let $(X_t)_{t\ge0}$ be Brownian motion on $\T$ with generator
$\Delta$, so the transition operator is $H_t$. Write $\E_x$ for
expectation starting at $x$. Define
\[
 \cM w(x)=\E_x\sup_{t\ge0}(H_t|w|)(X_t),\qquad
 \cN w(x)=\E_x\sup_{t\ge0}(H_{2t}|w|)(X_t).
\]
Only continuous inputs will be needed. Both operators preserve order
on nonnegative inputs, are sublinear, and commute with translations.

\begin{lem}\label{lem:max}
If $1<p<\infty$ and $p'=p/(p-1)$, then
$\norm{\cM w}_p\le p'\norm{w}_p$ and
$\norm{\cN w}_p\le(p')^2\norm{w}_p$.
Moreover, for $k,w\ge0$ continuous,
\begin{equation}\label{eq:commute}
                         \cN(k*w)\le k*\cN w .
\end{equation}
\end{lem}
\begin{proof}
Start $X$ with Haar distribution and fix $T>0$. By symmetry of the
heat kernel, $Y_s=X_{T-s}$, $0\le s\le T$, is a stationary Brownian
motion in its own filtration. Thus $(H_{T-s}|w|)(Y_s)$ is the
conditional expectation of $|w|(Y_T)$ at time $s$. Apply Doob's
maximal inequality \cite{Doo} on this interval, then conditional
Jensen given $X_0$. Let $T$ increase to infinity to obtain the first
bound. The identity
\[
 H_t|w|(x)=\E_x (H_{t/2}|w|)(X_{t/2})\le\cM w(x)
\]
gives $H_{2t}|w|\le H_t(\cM w)$ and hence $\cN w\le\cM(\cM w)$.
For \eqref{eq:commute}, use the same Brownian increments for all
starting points, and move the supremum inside the integral against
$k$. These operators take continuous inputs to continuous functions,
as one sees by using the same coupling and the modulus of continuity
of the input.
\end{proof}

\begin{lem}[Cost of the cutoff]\label{lem:cut}
For nonnegative continuous $f,w$, let $b_t=H_tf$ and
$d_t=H_{2t}w$. Then
\begin{equation}\label{eq:cutcost}
 \dtint\left(\frac{d_t}{b_t+d_t}\right)^2|b_t'|^2\,dx\,dt
                         \le \int_\T f\,\cN w .
\end{equation}
The integrand is taken to be zero if both inputs vanish.
\end{lem}
\begin{proof}
The zero cases are immediate. Use the stationary reversed process
$Y_s$ from Lemma~\ref{lem:max} and set
\[
 B_s=b_{T-s}(Y_s),\qquad
 D_s=\max_{0\le r\le s}d_{T-r}(Y_r).
\]
The first process is a martingale. The second is adapted, continuous,
nondecreasing and of finite variation. In particular
$D_s\ge\min_\T H_{2T}w>0$. Taking a running maximum is the essential
step. The instantaneous threshold can move in either direction, which
would give a term of unknown sign on differentiation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.72cm]
 \draw[->] (0,0)--(10.45,0) node[right] {$s$};
 \draw[->] (0,0)--(0,2.85);
 \draw[thin] (0,.65)--(.7,.45)--(1.6,1.52)--(2.1,1.05)--(2.7,1.28)
 --(3.2,.7)--(4.4,1.52)--(5.45,2.25)--(6.15,1.65)--(6.6,1.85)
 --(7.3,.6)--(8.15,1.36)--(9.1,1.08)--(10,1.55);
 \draw[very thick,dashed] (0,.65)--(.8682,.65)--(1.6,1.52)--(4.4,1.52)
 --(5.45,2.25)--(10,2.25);
 \draw[thin,dotted] (7.3,0)--(7.3,2.25);
 \draw (0,0)node[below]{$0$} (10,0)node[below]{$T$};
 \node at (8.55,2.58) {$D_s$};
 \node at (3.0,.36) {\small $d_{T-s}(Y_s)$};
\end{tikzpicture}
\caption{A schematic path in reverse time. At the dotted line the
current threshold is small, but the running maximum still retains
the previous peak. Each increase of the maximum has the right sign.}
\label{fig:running}
\end{figure}

Use the function from Section~\ref{sec:motivation} in the form
\[
 \Phi_D(a)=\int_0^a(a-r)\left(\frac{D}{r+D}\right)^2dr
          =Da-D^2\log(1+a/D).
\]
It is increasing in $D$, is bounded above by $Da$, and has
$\partial_a^2\Phi_D(a)=D^2/(a+D)^2$. This last expression increases
with $D$. The generator convention gives
$d[B]_s=2|b_{T-s}'(Y_s)|^2ds$. It\^o's formula \cite{RY} applied to
$\Phi_{D_s}(B_s)$, up to $T-\epsilon$, now gives
\begin{align*}
 \E\Phi_{D_{T-\epsilon}}(B_{T-\epsilon})
 &\ge \E\int_0^{T-\epsilon}
     \frac{D_s^2}{(B_s+D_s)^2}|b_{T-s}'(Y_s)|^2\,ds\\
 &\ge \int_\epsilon^T\int_\T
     \frac{d_t^2}{(b_t+d_t)^2}|b_t'|^2\,dx\,dt .
\end{align*}
The stochastic integral has mean zero on this truncated interval.
Both the initial value and the integral of
$\partial_D\Phi_{D_s}(B_s)\,dD_s$ are nonnegative. The second
inequality uses stationarity and $D_s\ge d_{T-s}(Y_s)$.

By bounded continuity we may send $\epsilon$ to zero. The left side
is then bounded by
\[
 \E[f(Y_T)D_T]=
 \E\left[f(X_0)\sup_{0\le t\le T}d_t(X_t)\right]
 \le\int_\T f\,\cN w .
\]
Let $T$ tend to infinity and apply monotone convergence.
\end{proof}

\begin{cor}\label{cor:R}
Suppose that $F$ is as in Section~\ref{sec:three} and
$\sup_a|\widehat F(a)|\le M$. Then the loss in \eqref{eq:d} satisfies
\begin{equation}\label{eq:Restimate}
                R\le 12M\norm{g}_2^2+27\norm{g}_{3/2}^3.
\end{equation}
\end{cor}
\begin{proof}
Take $w=3g*g$ in Lemma~\ref{lem:cut}. The functions are even, so
\begin{align*}
 R&\le3\int f\,\cN(g*g)\le3\int f\,(g*\cN g)\\
  &=3\int (f*g)\cN g
    =3\int (F*g+g*g)\cN g.
\end{align*}
The first summand is at most $12M\norm{g}_2^2$, by Parseval and
Lemma~\ref{lem:max} with $p=2$. For the second, H\"older's and Young's inequalities
and Lemma~\ref{lem:max} with $p=3/2$ give
\[
 3\int (g*g)\cN g
  \le3\norm{g*g}_3\norm{\cN g}_{3/2}
  \le27\norm{g}_{3/2}^3 .\qedhere
\]
\end{proof}

The critical exponent in Proposition~\ref{prop:critical} now has a simple explanation.
If all three copies of $g$ are to be measured in the same $L^p$
space, the convolution of two must belong to $L^{p'}$. The equation
$2/p=1+1/p'$ gives $p=3/2$. The exponent is thus selected by the
reappearance of the negative part in $f*g=F*g+g*g$.

\section{The cube-root bound for Chowla's problem}\label{sec:unit}

Return to $F=\sum_{a\in S}e_a=2C_A$ and $n=|S|=2N$. We first
give a short proof of Theorem~\ref{thm:main} with a constant cutoff.
The moving cutoff will then recover the critical integral estimate.

\subsection{A direct proof of Theorem~\ref{thm:main}}\label{sec:direct}
Set $K=-\min F$, $q=K+F$ and $h=K^2-K$. The nonnegative function
$q$ has mean $K$ and a Fourier coefficient equal to $1$, so $K\ge1$.
The identity $F*F=F$ gives
\[
             q*q=q+h .
\]
For $u_t=H_tq$ choose $\psi_t=u_tu_t'/(u_t+h)$. Apply the first
square inequality in the proof of Lemma~\ref{lem:three} to $u_t$.
Since $\psi_t$ is odd, its constant mode vanishes. Consequently
\[
 2\ip{\psi_t}{F_t*\psi_t}
    \le\int_\T (u_{2t}+h)\frac{\psi_t^2}{u_t}
    \le\int_\T u_{2t}\frac{|u_t'|^2}{u_t}
                 +\int_\T|u_t'||u_t'-\psi_t|.
\]
Apply \eqref{eq:primitive} to $q$ with $D=h$ and integrate in time.
Since $u_t$ tends to the constant $K$, we obtain
\[
 R_0:=\int_0^\infty\norm{u_t'-\psi_t}_2^2\,dt
      =\int_\T\Phi_h(q)-\Phi_h(K)\le hK ,
\]
with $h=0$ interpreted by continuity.

Here and below we use positivity of the Fourier multiplier $F_t*$.
For a positive semidefinite operator $P$ and any $v,z$,
\begin{equation}\label{eq:tangent}
       \ip{v}{Pv}\ge\ip{z}{Pz}+2\ip{v-z}{Pz}.
\end{equation}
By \eqref{eq:lifetime},
\begin{equation}\label{eq:lowerid}
 \int_0^\infty\ip{F_t'}{F_t*F_t'}\,dt=\frac n3,\qquad
 \int_0^\infty\norm{F_t*F_t'}_2^2\,dt=\frac n4 .
\end{equation}
Apply \eqref{eq:tangent} with $z=F_t'=u_t'$ and integrate.
Cauchy--Schwarz bounds the total error on the left by
$2\sqrt{nR_0}$. The right-hand side is at most
$(\tfrac23-\omega)n+\sqrt{nR_0/2}$ by Lemma~\ref{lem:heat}.
Comparing the two sides as in the introduction gives
\[
 \omega n\le 2\sqrt{nR_0}+\sqrt{nR_0/2},\qquad
 n\ll R_0\le (K^2-K)K\le K^3 .
\]
This proves \eqref{eq:cubic} and hence \eqref{eq:chowla}, since
$K=2K(A)$ and $n=2N$.

\subsection{The critical estimate for unit coefficients}
We now use $b_t=H_tf$ and the moving cutoff \eqref{eq:d}.
The distance from the Fourier test $F_t'$ is controlled by
\begin{equation}\label{eq:dist}
 \left(\int_0^\infty\norm{\psi_t-F_t'}_2^2\,dt\right)^{1/2}
       \le \sqrt R+\norm{g}_2/\sqrt2 ,
\end{equation}
since $b_t'=F_t'+G_t'$. From \eqref{eq:tangent} and
\eqref{eq:lowerid} we obtain the lower estimate
\[
 2\int_0^\infty\ip{\psi_t}{F_t*\psi_t}\,dt
     \ge\tfrac23 n-2\sqrt n\,(\sqrt R+\norm{g}_2/\sqrt2).
\]
For the upper estimate, $E=0$, $F*g=\Pi_Sg$ and
$\var(f)\le \norm{f}_2^2\le n$. Lemmas~\ref{lem:upper},
\ref{lem:heat} and \ref{lem:bell} imply
\[
 \omega\sqrt n\ll\sqrt R+\norm g_2 .
\]
Since $\omega>0$, Corollary~\ref{cor:R} with $M=1$ gives
\begin{equation}\label{eq:mainraw}
                       n\ll\norm{g}_2^2+\norm{g}_{3/2}^3 .
\end{equation}
The bound $g\le n$ gives
$\norm{g}_2^2\le\sqrt n\int g^{3/2}$. Dividing \eqref{eq:mainraw} by
$n$ and writing $z=n^{-1/2}\int g^{3/2}$, we obtain $1\ll z+z^2$,
and hence $z\gg1$. Recalling $F=2C_A$ proves Proposition~\ref{prop:critical} for unit weights.

\begin{rem}\label{rem:alternative}
One can also avoid Lemma~\ref{lem:bell} in the unweighted integral
proof. Include $4|\Pi_Sg|$ in $w$ alongside $3g*g$, so the last term
of \eqref{eq:upper} is absorbed into the cutoff. This adds at most
$16\sqrt n\norm{g}_2$ to \eqref{eq:Restimate} by Lemma~\ref{lem:max}.
Young's scalar inequality absorbs this term after squaring, giving
\eqref{eq:mainraw} again. For weights, the linear estimate
\eqref{eq:bell} is preferable because it keeps the cost of
$E$ linear in its norm.
\end{rem}

\section{Ruzsa's question and weighted sums}\label{sec:weights}

When the coefficients vary, replacing them by one term by term would
discard the cancellation in the sum. The square suggests a different
quantity to measure. Its diagonal sees the square of each Fourier
coefficient, while its cross term sees the cube. We first choose the
unit of measurement so that the total quadratic and cubic masses
agree.

\subsection{The coefficient defect}
Let $S=-S\subset\Z\setminus\{0\}$ be finite and nonempty. Suppose
$d_{-a}=d_a>0$ for $a\in S$. Define
\begin{equation}\label{eq:normal}
 m=\frac{\sum_{a\in S}d_a^3}{\sum_{a\in S}d_a^2},\qquad
 c_a=\frac{d_a}m,\qquad F=\sum_{a\in S}c_a e_a,\qquad
 n=\sum_{a\in S}c_a^2=\sum_{a\in S}c_a^3 .
\end{equation}
Here $n$ denotes the normalized quadratic mass, which can differ from
$|S|$. Write
\[
 M=\max_{a\in S}c_a,\qquad
 \delta=\frac{\norm{F*F-F}_2}{\sqrt n}.
\]
If $\mu_a=d_a^2/\sum d_j^2$, then
\begin{equation}\label{eq:defect}
 \delta^2=\frac{\sum(c_a^2-c_a)^2}n
 =\frac{\sum\mu_a(d_a-m)^2}{m^2},
 \qquad \sum c_a^4=(1+\delta^2)n .
\end{equation}
Thus the relevant error is a relative standard deviation, with larger
coefficients counted more heavily. Under this normalization the defect
also satisfies $\ip{F}{F*F-F}=0$.

\begin{prop}[Weighted estimate]\label{prop:weighted}
With the notation in \eqref{eq:normal}--\eqref{eq:defect}, set
$g=F_-$ and let $R$ be as in \eqref{eq:d}. For $\omega$ and
$\kappa$ as in Lemmas~\ref{lem:heat} and~\ref{lem:bell},
\begin{equation}\label{eq:weighted}
 (\omega-\kappa\delta)\sqrt n\ll_M\sqrt R+\norm g_2 .
\end{equation}
In particular, if $0<c_0\le c_a\le C_0$ and
$\omega-\kappa\delta\ge\gamma>0$, then
$\int g^{3/2}\gg_{c_0,C_0,\gamma}\sqrt n$.
\end{prop}
\begin{proof}
Write $Q=2\int_0^\infty\ip{\psi_t}{F_t*\psi_t}\,dt$.
The normalization in \eqref{eq:normal} keeps the cross term
unchanged. Indeed the two integrals in \eqref{eq:lowerid} now
equal $\sum c_a^3/3=n/3$ and $\sum c_a^4/4\le M^2n/4$.
The multiplier $F_t*$ is positive semidefinite. Hence
\eqref{eq:tangent} and \eqref{eq:dist} give
\[
 Q\ge\tfrac23 n-O_M\big(\sqrt n\,(\sqrt R+\norm g_2)\big).
\]
For the diagonal use $\var(f)\le n$, $\norm{F*g}_2\le M\norm g_2$
and $\norm E_2=\delta\sqrt n$ in \eqref{eq:upper}. The two heat
estimates give
\[
 Q\le \big(\tfrac12+\omega+\kappa\delta\big)n
              +O_M\big(\sqrt n\,(\sqrt R+\norm g_2)\big).
\]
The defect enters linearly because we used \eqref{eq:bell} before
taking the square root of the cutoff loss. Subtracting gives
\eqref{eq:weighted} by $2/3-1/2=2\omega$. If the remaining gap
is bounded below by $\gamma$, Corollary~\ref{cor:R} gives
\eqref{eq:mainraw} with the indicated dependence. Finally
$g\le\sum c_a\le n/c_0$, so the same absorption as in
Section~\ref{sec:unit} applies.
\end{proof}

\subsection{From a coefficient interval to a uniform estimate}
Suppose $0<l\le d_a\le h$ for all $a$. Averaging
$(d_a-l)(h-d_a)\ge0$ with weights $\mu_a$ gives
\begin{equation}\label{eq:interval}
 \delta^2\le\frac{(h-m)(m-l)}{m^2}
           \le\frac{(h-l)^2}{4hl}.
\end{equation}
The middle expression is largest at the harmonic mean
$m=2hl/(h+l)$. Also $l/h\le c_a\le h/l$.

For a symmetric interval $[1-\varepsilon,1+\varepsilon]$,
$0\le\varepsilon<1$, the sufficient condition becomes
\begin{equation}\label{eq:margin}
 \underbrace{\kappa\,\frac{\varepsilon}{\sqrt{1-\varepsilon^2}}}
             _{\text{coefficient cost}}
 <\underbrace{\omega}_{\text{remaining gap}}
 \quad\Longleftrightarrow\quad
 \varepsilon<\frac{\omega}{\sqrt{\kappa^2+\omega^2}} .
\end{equation}
For each fixed $\varepsilon$ satisfying \eqref{eq:margin} the
constants are uniform over the whole interval.

\begin{proof}[Proof of Proposition~\ref{prop:critical}]
Take $S=A\cup(-A)$ and extend the coefficients evenly. For Ruzsa's
interval $\varepsilon=1/100$. It suffices to observe that
\[
 \frac{\omega}{\sqrt{\kappa^2+\omega^2}}>
 \frac{\omega}{2+\omega}=\frac1{25}
\]
by $\kappa<2$. Apply
Proposition~\ref{prop:weighted} and use $F=2C_{A,d}/m$,
$n\asymp N$ and $m\asymp1$ to obtain
$\int_\T(C_{A,d})_-^{3/2}\,dx\gg\sqrt N$.
\end{proof}

\begin{rem}[Scope of the interval bound]
The last comparison also covers the two- and four-percent
intervals, including $[0.96,1.04]$. This supplementary observation
uses the relation between the two coefficients in \eqref{eq:parabola}. No optimality
of \eqref{eq:margin} is asserted. The argument gives no such
uniform conclusion for all positive weights, for unbounded
multiplicities of frequencies, or for arbitrary phases.
\end{rem}

\section{What would improve the cube root?}\label{sec:beyond}

We return to unit coefficients, $n=|S|$, $F=\sum_{a\in S}e_a$ and
$K=-\min F$. This section separates a necessary condition for a small
minimum, a proposed test using additional arithmetic information, and
the remaining heuristic. No estimate here is used in the proof of
Theorem~\ref{thm:main}.

\subsection{Two necessary conditions}
If $K\le Cn^{1/3}$, \eqref{eq:spread} implies that the negative part
is large on a set of measure bounded below in terms of $C$. There is
a constraint in frequency space as well. Define
\[
 r(a)=|\{b\in S:a-b\in S\}|,\qquad T=\sum_{a\in S}r(a)=\int F^3.
\]
By symmetry, $r(a)=|S\cap(S+a)|$ and $T$ counts ordered triples
in $S^3$ with sum zero. Set $q=K+F\ge0$. Cauchy--Schwarz gives
\[
 (K^2+n)^2=\left(\int q^2\right)^2
      \le K\int q^3=K(K^3+3Kn+T).
\]
Thus
\begin{equation}\label{eq:smallT}
                         n^2\le KT+K^2n.
\end{equation}
In particular, $K\le Cn^{1/3}$ forces $T\gg_C n^{5/3}$ for large $n$.
If $T\le n^{5/3-\alpha}$, $\alpha>0$, splitting according to the
larger term in \eqref{eq:smallT} already gives
$K\gg\min(n^{1/3+\alpha},\sqrt n)$.

\subsection{A proposed test for large triple counts}
The next criterion was originally proposed without a full
derivation. We give the additional calculation for a square with
unequal densities here for scrutiny. We keep the criterion separate
from the main theorem. Put
\[
 V=\sum_{a\in S}\big(r(a)-T/n\big)^2.
\]
The proposed criterion is
\begin{equation}\label{eq:candidate}
 V\le\eta^2 T^2/n\quad\Longrightarrow\quad T\ll K^2 n
 \qquad\text{for a sufficiently small absolute $\eta>0$.}
\end{equation}
The reason for trying $q^2$ as a density is the exact formula
$\widehat{q^2}(a)=2K+r(a)$ on $S$. It converts the arithmetic
variance into an $L^2$ error while keeping all the Fourier
coefficients of the outer density nonnegative.

Here are the details of the proposed reduction. Write $u_t=H_tq$,
$P=q^2$, $m_2=\int P=K^2+n$, $\lambda=2K+T/n$ and
$L=\Pi_SP-\lambda F$. Then $\norm{L}_2^2=V$. Fix $0<\rho<1$,
put $H=\rho n/K$, and set
\[
 w_t=\frac{u_tu_t'}{u_t+H},\qquad v_t=u_t'-w_t,\qquad
 c_t=u_t*u_t=u_{2t}+K^2-K.
\]
The constant cutoff identity from Section~\ref{sec:unit} gives
$\int_0^\infty\norm{v_t}_2^2dt\le HK=\rho n$.

At a fixed sum $x=y+z$, apply Cauchy--Schwarz with density
$u_t(y)u_t(z)$ to $w_t(y)/u_t(y)+w_t(z)/u_t(z)$. Its unnormalized
first moment is $2(u_t*w_t)(x)$ and the mass is $c_t(x)$.
Multiply by $P(x)$ and integrate. The oddness of $w_t$ gives
\begin{equation}\label{eq:outer}
 2\cR:=2\dtint P\frac{|u_t*w_t|^2}{c_t}\,dx\,dt
 \le\int_0^\infty\left(\int_\T(P*u_t)\frac{w_t^2}{u_t}
                  -\ip{w_t}{P*w_t}\right)dt .
\end{equation}
The first term uses
$P*u_t=Km_2+\lambda(u_t-K)+H_tL$.
Now $w_t^2/u_t\le |u_t'|^2/(4H)$ and $w_t^2\le |u_t'|^2$.
The error involving $H_tL$ costs $O(\sqrt{nV})$ by
Lemma~\ref{lem:bell}, since $|H_tL|\le\sqrt2 H_{2t}|L|$ by comparison
of the periodized Gaussian kernels. Since $\widehat P\ge0$, the
second term satisfies
\[
 \int_0^\infty\ip{w_t}{P*w_t}\,dt
 \ge \frac{\lambda n}{2}-\sqrt{2\rho n}\,
                         (\lambda^2n+V)^{1/2}.
\]
Indeed, apply \eqref{eq:tangent} at $u_t'$ and use Parseval on $S$.
The term $\lambda n/2$ cancels the corresponding diagonal term.
For $K^2\le n$ this yields
\begin{equation}\label{eq:outerupper}
 \cR\ll K^2 n/\rho+\sqrt{nV}+
                   \sqrt\rho\big(T+Kn+\sqrt{nV}\big).
\end{equation}
If $K^2>n$, the target inequality for $T$ is immediate from $T\le n^2$.

For comparison from below, Cauchy--Schwarz gives
\begin{equation}\label{eq:outerlower}
 \left|\dtint q(u_t*w_t)u_{2t}'\,dx\,dt\right|^2
 \le\cR\left(\frac{3Kn+T}{12}+\frac{(K^2-K)n}{4}\right).
\end{equation}
In fact the second factor is $\iint c_t|u_{2t}'|^2\,dx\,dt$,
by integrating the derivative of $\int u_s^3$ in $s$. Replacing $w_t$
in the left integral by $u_t'$ changes it by at most
\[
 \frac{\sqrt{\rho n}}2
       \left(\sum_{a\in S}(K+r(a))^2\right)^{1/2}.
\]
To see this, move the convolution with $u_t$ onto $q u_{2t}'$.
The zero mode vanishes by oddness. At $a\in S$ the resulting
coefficient has $L^2(dt)$ norm at most $(K+r(a))/2$, by the
triangle inequality and \eqref{eq:lifetime} for each differentiated
mode.

After replacement the integral is
\[
 \dtint q|u_{2t}'|^2\,dx\,dt
  =\frac{Kn}{4}+
   \frac12\sum_{\substack{a+b+c=0\\a,b,c\in S}}\frac{-ab}{a^2+b^2}
  \ge\frac{Kn}{4}+\frac T{20}.
\]
The last step uses the symmetry of the triples. Individual summands
can have either sign. On averaging over the three choices of the
undifferentiated frequency, the only variation comes from the
squared differences of the frequencies. Indeed, if $a+b+c=0$, then
\[
 \sum_{\rm cyc}\frac{-ab}{a^2+b^2}
 =\frac3{10}
  +\frac{(a-b)^2(b-c)^2(c-a)^2}
  {10(a^2+b^2)(b^2+c^2)(c^2+a^2)} .
\]
This follows by clearing denominators and substituting $c=-a-b$.
Thus the cyclic average is at least $1/10$, with equality when
two frequencies coincide.

Under the variance assumption, the replacement error is
$O(\sqrt\rho\,(Kn+T))$ for $\eta\le1$. In the range $T\ge K^2n$,
\eqref{eq:outerlower} therefore gives $\cR\gg T$ when $\rho$ is
sufficiently small. In \eqref{eq:outerupper} the remaining errors
are $O((\eta+\sqrt\rho)T)$. Taking first $\rho$ and then $\eta$
small gives the proposed estimate \eqref{eq:candidate}. This
calculation depends on the variance hypothesis throughout the
comparison. The ordinary triple count alone gives no such hypothesis.

\subsection{The missing step}
If \eqref{eq:candidate} applies and $T\ge n^{5/3+\alpha}$, it would
give $K\gg n^{1/3+\alpha/2}$. Even with this improvement, two
possibilities would remain. The count could have order $n^{5/3}$,
or the variance could be large enough that $\sqrt{nV}$ in
\eqref{eq:outerupper} is comparable to $T$.

A possible approach in the latter case is to replace $q^2$ by the
square of a polynomial with nonnegative even Fourier weights, chosen
to reduce the variation of the convolution on $S$. This would require
a simultaneous lower bound for the weighted version of the cyclic
sum. Concentrating on frequencies of small overlap can reduce both
the variance and the sum one wants to retain. No choice of weights
meeting both requirements for arbitrary $S$ is known from this
argument. At the critical count, \eqref{eq:smallT} and
\eqref{eq:candidate} are compatible at the same power. Further reducing the cost of changing heat times alone cannot
give a universal exponent above $1/3$.

\appendix
\section{The mixed estimate at two heat speeds}\label{app:mixed}

\begin{proof}[Proof of Lemma~\ref{lem:bell}]
The desired integrand is $(y/x)|x'|^2$, where $x$ moves at speed
one and $y$ at speed two. If we differentiate $\int_\T\cB(x,y)$
and integrate by parts, the coefficients on the diagonal of the
resulting form are the two speeds. The coefficient of the mixed
term is their sum. Thus we seek
\begin{equation}\label{eq:hess}
 \cB_{xx}P^2+3\cB_{xy}PQ+2\cB_{yy}Q^2\ge (y/x)P^2 .
\end{equation}

\proofstep{Choosing the curvature}
Homogeneity suggests $\cB(x,y)=x^2/2+y^2\phi(r)$ with $r=x/y$.
The term $x^2/2$ already supplies enough curvature for $r\ge1$.
For $r<1$ we want a surplus to control the mixed derivative.
Reflecting the deficit into an equal surplus gives
\[
 \cB_{xx}-1/r=|1-1/r|,\qquad \phi''(r)=2(1/r-1)_+ .
\]
Taking $\phi$ constant on $[1,\infty)$ determines it up to one
additive constant,
\[
 \phi(r)=
 \begin{cases}
 b+2r\log r-r^2,&0<r\le1,\\
 b-1,&r\ge1.
 \end{cases}
\]
For $b\ge1$ this yields a $C^2$ function on the open quadrant with
\begin{equation}\label{eq:Bsize}
 \tfrac12x^2\le\cB(x,y)\le\tfrac12x^2+b y^2,
\end{equation}
since $\phi$ decreases from $b$ to $b-1$.

\proofstep{Determining the additive constant}
For $r\ge1$, \eqref{eq:hess} now holds. For $r<1$ the two remaining
derivatives are $\cB_{xy}=2\log r$ and $\cB_{yy}=2(b-r)$.
The determinant condition for \eqref{eq:hess} is
\[
 4b\ge 4r+\frac{9r\log^2r}{1-r}.
\]
Put $s=\sqrt r$. The inequality $\sqrt s\,|\log s|\le1-s$
follows from $\sinh v\ge v$ with $v=-\tfrac12\log s$.
The resulting upper bound has an exact maximum,
\[
 4r+\frac{9r\log^2 r}{1-r}
 \le 4s^2+\frac{36s(1-s)}{1+s}
 =7-\frac{(1-2s)^2(7-s)}{1+s}\le7 .
\]
Thus $4b=7$ suffices. The maximum at $s=1/2$ concerns the
upper bound only. We do not need the optimal mixed constant.

\proofstep{Returning to the integral}
For nonzero inputs take $x=H_tu$ and $y=\rho H_{2t}v$, $\rho>0$.
By \eqref{eq:hess},
\[
 -\frac{d}{dt}\int_\T\cB(x,y)
 =\int_\T\big(\cB_{xx}(x')^2+3\cB_{xy}x'y'+2\cB_{yy}(y')^2\big)
 \ge\int_\T\frac yx|x'|^2 .
\]
Integrate from $\epsilon$ to $T$, use \eqref{eq:Bsize} at both
endpoints and let $\epsilon\downarrow0$, $T\uparrow\infty$.
The final constant mode subtracts $(\int u)^2/2$, giving
\[
 \rho\cI(u,v)\le\tfrac12\var(u)+b\rho^2\norm v_2^2 .
\]
Optimizing in $\rho$ proves \eqref{eq:bell} with
$\kappa=\sqrt{2b}=\sqrt{7/2}<2$. Vanishing inputs give zero.
\end{proof}

\renewcommand{\bibliofont}{\fontsize{9}{11.5}\selectfont}

\end{document}